\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title[Complementary divisors of prime powers minus one]{A rigidity theorem for complementary divisors of prime powers minus one}
\author{Yuto Niwa}
\address{Independent Researcher, Japan}
\email{yutoniwa0118@gmail.com}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
Let $\ell$ be prime and $n$ a positive integer. We classify all ordered
factorizations $\ell^n-1=DE$ with $D,E>1$ and
$\tau=v_\ell(D-1)>n/4$. Writing $x=\ell^\tau$, the factorizations
of $x^2-1$ and $x^3-1$ with $E=x-1$ account for every case except
$2^{11}-1=89\cdot23$. The proof reduces the problem to two integral
equations. A descent eliminates one sign and reduces the other to a
Lucas sequence. We give an elementary proof of the required
prime-power restriction on its terms. Both directions of the classification and the equality of the
valuations have been checked in Lean.
\end{abstract}
\maketitle
\section{Statement and context}
Write $v_\ell(a)$ for the exponent of the prime $\ell$ in a nonzero
integer $a$. Throughout, the factors form an ordered pair.
\begin{theorem}\label{main}
Let $\ell$ be a prime, $n\ge1$, and $D,E>1$ integers such that
$DE=\ell^n-1$. Then
\[
  v_\ell(D-1)=v_\ell(E+1)=:\tau .
\]
If $4\tau>n$, put $x=\ell^\tau$. Exactly one row of the following
table applies.
\[
\begin{array}{c|c|c}
\text{Condition}&D&E\\ \hline
 n=2\tau,\ x>2 &x+1&x-1\\
 n=3\tau,\ x>2 &x^2+x+1&x-1\\
 (\ell,n,\tau)=(2,11,3)&89&23
\end{array}
\]
Conversely, each row gives a factorization with the indicated depth.
\end{theorem}
\begin{corollary}\label{prime}
For any prime $\ell$ and any prime $p\ge5$ with $(\ell,p)\ne(2,11)$, every
divisor $1<d<\ell^p-1$ of $\ell^p-1$ satisfies
\[
 \max\{v_\ell(d-1),v_\ell(d+1)\}\le\lfloor p/4\rfloor .
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{main} first with $D=d$ and then with $E=d$.
Neither $2$ nor $3$ divides $p$.
\end{proof}
The strict inequality matters for general exponents. For instance
$2^{12}-1=105\cdot39$ has depth $3$. This example leaves open the
question of an optimal bound for prime exponents.

\subsection*{Related work}
For a general integer $N$, Lenstra~\cite{Lenstra} bounded the number
of divisors in a reduced residue class modulo $s$ when
$s\ge N^\alpha$ for fixed $\alpha>1/4$. Coppersmith, Howgrave-Graham
and Nagaraj~\cite{CHN} gave a constructive treatment and sharpened the
bound. Here $N=\ell^n-1$, $s=\ell^\tau$, and the residue class is
$1$. The exponent $\tau/n$ can approach $1/4$ from above.
Our purpose is to determine the divisors themselves under this
special relation between $N$ and $s$. The valuation of a Lucas
sequence is a separate, well-studied question; see Sanna~\cite{Sanna}.
We include the short calculation needed here.

Version 1 of this paper~\cite{vone} considered $\ell=2$ and odd prime
exponents. We retain its descent, isolate the two families that arise
for unrestricted exponents, and replace the parity argument in the
descent by a coprimality condition valid for every prime base.

\section{Reduction to a signed system}
Since $0<D-1<\ell^n$ and $\ell\nmid D$, the identity
$D(E+1)=\ell^n+(D-1)$ proves equality of the valuations.
Assume $4\tau>n$ and write
\[
  D=xA+1,\qquad E=xC-1,\qquad \ell\nmid AC .
\]
Both $A$ and $C$ are positive. The inequality
$DE\ge(x+1)(x-1)$ gives $n\ge2\tau$, with equality precisely when
$A=C=1$. This gives the first row. Suppose henceforth $n>2\tau$.
Expanding $DE+1$ and dividing first by $x$ and then by $x^2$
gives an integer $j$ with
\begin{equation}\label{basic}
 C-A=xj,\qquad AC+j=\ell^{n-2\tau}.
\end{equation}
We have $j\ne0$ since $\ell\nmid AC$. If $j>0$, then
$AC+j=A^2+j(xA+1)>x$. For $j=-q<0$,
\[
 AC+j=C^2+q(xC-1)\ge x,
\]
with equality precisely for $C=q=1$. Thus $n\ge3\tau$, and equality
gives the second row. In both rows $E>1$ requires $x>2$.

It remains to consider $3\tau<n<4\tau$. Put
\[
 H=\ell^{n-3\tau},\qquad y=\ell^{4\tau-n}.
\]
Then $x=Hy$, $H,y\ge2$, and $AC+j=xH$. Let $q=|j|$,
$r=\min(A,C)$, $\varepsilon=-\operatorname{sgn}(j)$ and $a=H-qr$.
The larger of $A,C$ is $r+qx$. Hence
\begin{equation}\label{signed}
 H=qr+a,\qquad r^2=aHy+\varepsilon q.
\end{equation}
Reducing the second equality modulo $\ell$ gives $\ell\nmid q$.
In particular $\gcd(q,y)=\gcd(q,H)=\gcd(q,a)=1$.
If $a=0$, then $H=qr$ contradicts $\ell\nmid qr$.
If $a=-d<0$, necessarily $\varepsilon=1$ and $q=r^2+dx$, so
$H=r^3+d(xr-1)\ge x$, also impossible. Thus $a>0$.

\section{Descent}
\begin{lemma}\label{descent}
Let $H,q,r,a,y$ be positive integers satisfying \eqref{signed},
with $y\ge2$, $\gcd(q,a)=\gcd(q,y)=1$ and $\varepsilon\in\{-1,1\}$.
Then $\varepsilon=q=1$. Every such pair $(H,r)$ is obtained from
$(1,1)$ by one or more applications of
\[
 (H',r')\longmapsto ((y+1)H'+r',\,yH'+r').
\]
\end{lemma}
\begin{proof}
Keep $q,y,\varepsilon$ fixed. Set $c=r-aqy$ and $b=a-qc$.
By direct substitution,
\begin{equation}\label{step}
 cr=a^2y+\varepsilon q,\qquad
 c^2=aby+\varepsilon q,\qquad a=qc+b .
\end{equation}
For $\varepsilon=-1$ we have
$r^2=ay(qr+a)-q\ge q(2r-1)+2$, so $q<r$.
If $c<0$, then $r\le q-a^2y<q$, a contradiction.
If $c=0$, then $q=a^2y$, contradicting $\gcd(q,y)=1$.
Thus $c>0$ and $aby=c^2+q>0$, so $b>0$.

For $\varepsilon=1$ we immediately have $c>0$. If $b=-e<0$,
then $a+e=qc$ and $(a-1)(e-1)\ge0$ give $ae\ge qc-1$. Thus
\[
 0<q-c^2=aye\ge2(qc-1)\ge2(q-1).
\]
This is impossible since $q-c^2\le q-1$. If $b=0$, then $a=qc$
and $\gcd(a,q)=1$ imply $q=1$. Now $c^2=q$ gives $c=a=1$,
whence $r=y+1$ and $H=y+2$.

Whenever $b>0$, equations \eqref{step} replace $(H,r,a)$ by
$(a,c,b)$ with $\gcd(b,q)=\gcd(a,q)=1$ and $a<H$. No power
condition on the new first component is needed. The descent must
stop, so the only possibility is the positive sign with $q=1$.
Reversing a step gives the stated map, which also sends $(1,1)$ to
the terminal pair $(y+2,y+1)$.
\end{proof}

\section{The Lucas sequence}
The matrix in Lemma~\ref{descent} has trace $y+2$ and determinant
$1$. Its successive first components, starting with $1,y+2$, are
therefore $U_1,U_2,\ldots$, where
\[
 U_0=0,\qquad U_1=1,\qquad U_{k+2}=(y+2)U_{k+1}-U_k.
\]
In particular $H=U_k$ for some $k\ge2$. The differences satisfy
$U_{k+2}-U_{k+1}=yU_{k+1}+(U_{k+1}-U_k)$, so $U_k>k$ for $k\ge2$.
Induction on $m$ proves
\[
 U_{m+d}=U_dU_{m+1}-U_{d-1}U_m \qquad(d\ge1,\ m\ge0).
\]
Taking $m$ successively equal to $0,d,2d,\ldots$ gives
$U_d\mid U_k$ whenever $d\mid k$.

\begin{lemma}\label{lucas}
If $y$ and $U_k$ are positive powers of the same prime $\ell$
and $k\ge2$, then $\ell=y=k=2$ and $U_k=4$.
\end{lemma}
\begin{proof}
The recurrence gives $U_k\equiv k\pmod\ell$. Hence $\ell\mid k$
and $U_\ell\mid U_k$. For odd $\ell$ we show $v_\ell(U_\ell)=1$.
In fact,
\[
 U_i\equiv i+\binom{i+1}{3}y\pmod{y^2}.
\]
To verify this, set $B_i=\binom{i+1}{3}$. The recurrence modulo
$y^2$ gives the claimed formula by induction since
$B_0=B_1=0$ and $B_{i+2}-2B_{i+1}+B_i=i+1$.
For $\ell\ge5$, $\ell\mid\binom{\ell+1}{3}$, hence
$U_\ell\equiv\ell\pmod{\ell^2}$. For $\ell=3$, we have
$U_3=(y+1)(y+3)$. Writing $y=3^j$ with $j\ge1$ gives
$3\nmid y+1$ and $3\nmid 1+3^{j-1}$, as required.
Since $U_\ell>\ell$, it has a prime divisor other than $\ell$,
contradicting $U_\ell\mid U_k$.

Now let $\ell=2$. Since $U_2=y+2$ divides $U_k$, it is a power
of two. This forces $y=2$, as $4\mid y$ would give $y+2>2$
with valuation one. If $k$ has an odd prime divisor $d$, then
$U_d>1$ is odd and divides $U_k$. Hence $k$ is a power of two.
If $4\mid k$, then $U_4=56$ divides $U_k$, again impossible.
Thus $k=2$ and $U_k=4$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The two lemmas give $\ell=2$, $H=4$, $y=2$, and $x=8$.
Thus $\tau=3$ and $n=3\tau+2=11$. Since $k=2$, the pair is
the terminal pair, with $r=3$. The sign and $q=1$ give $j=-1$,
so $C=3$, $A=11$ and $(D,E)=(89,23)$.
Conversely, the first two rows follow by multiplying out and using
$E+1=x$. In the last row $89\cdot23=2047$ and $23+1=3\cdot 2^3$.
The three conditions are mutually exclusive.
\end{proof}

\section*{Formal verification and disclosure}
Lean 4.25.2 with mathlib v4.25.2 checked both directions of
Theorem~\ref{main}, including the valuation identity. In the namespace
\texttt{PrimePowerRigidity}, the declarations
\texttt{prime\_power\_rigidity} and \texttt{converse} depend only on
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The formal proof uses a doubling argument for the binary case.
The \href{https://github.com/k8-glitch/mersenne-rigidity/blob/c5b4e853a628207726c713416b8e2a5fa6e5f86e/PrimePowerRigidity.lean}{Lean source at commit \texttt{c5b4e853a6}} is available on GitHub.\par
ChatGPT developed the generalization, generated the manuscript and
Lean proof, and assisted with literature searches and verification.
We make no claim of priority.

\end{document}